\documentclass[11pt]{amsart}
\usepackage[a4paper,margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{hypothesis}[theorem]{Standing data}
\newcommand{\st}{\operatorname{st}}
\newcommand{\en}{\operatorname{en}}
\begin{document}
\title[The degree pair $(84,126)$ in the plane Jacobian problem]{The degree pair $(84,126)$ in the plane Jacobian problem:\\ exclusion of the shape with final corner $(19/7,5)$}
\author{David Niedbala Giraudin}
\address{Independent researcher, France}
\thanks{ORCID: 0009-0009-1526-1178}
\date{20 November 2026}
\begin{abstract}
In the list of Guccione, Guccione, Horruitiner and Valqui of the possible shapes of a
counterexample to the plane Jacobian conjecture with degrees at most $150$, two shapes have
maximal degree $126$. One of them consists of the standard $(2,3)$-pairs of degrees $(84,126)$
with starting corner $(7,35)$ and final corner $(19/7,5)$, normalised as in Corollary 5.21 of
Guccione--Guccione--Valqui. We show that no such pair exists.
The two sides of the Newton polygon are described by the results of
Guccione--Guccione--Valqui; in suitable polynomial coordinates they confine the pair to an
explicit finite system of polynomial equations, which is solved order by order and has no
solution. All statements are proved relative to the cited results; the final step is an exact
computation, reproduced by an ancillary script (SymPy, and Singular for one ideal membership).
The other shape of maximal degree $126$ is the subject of a companion note. The argument
has not yet been examined by specialists.
\end{abstract}
\maketitle

\section{Statement}
Throughout, $K$ is an algebraically closed field of characteristic zero, $L=K[x,y]$,
$[P,Q]=P_xQ_y-P_yQ_x$ and $(m,n)=(2,3)$. We use the notation of \cite{GGV1}: for a weight
$(\rho,\sigma)$, $v_{\rho,\sigma}$ is the weighted degree, $\ell_{\rho,\sigma}$ the leading form,
$\st_{\rho,\sigma}$ and $\en_{\rho,\sigma}$ its end points; $L^{(l)}=K[x^{\pm1/l},y]$.
\emph{Standard $(m,n)$-pairs}, their \emph{starting triple} and their \emph{regular corners}
are defined in \cite[Definitions 4.3, 6.2, 5.5]{GGV1}. Put $t:=xy^7$.

\begin{hypothesis}\label{data}
$(P,Q)$ is a standard $(2,3)$-pair in $L$ with $[P,Q]=J\in K^\times$, $\deg P=84$,
$\deg Q=126$, starting triple $\bigl((7,35),(2,0),(7,-1)\bigr)$, and
$(-1,1)<\operatorname{Succ}_P(1,0)<(-1,0)$ as in \cite[Corollary 5.21(4)]{GGV1}. Thus, after
rescaling $P$ and $Q$:
\begin{enumerate}[label=(D\arabic*),leftmargin=3em]
\item the support of $P$ lies in $\{(i,j):7i-j\le 28\}$, that of $Q$ in $\{7i-j\le 42\}$, and
\[
\ell_{7,-1}(P)=\lambda_P\bigl(x^2h(t)\bigr)^2,\qquad \ell_{7,-1}(Q)=\lambda_Q\bigl(x^2h(t)\bigr)^3,
\qquad \lambda_P,\lambda_Q\in K^\times,
\]
with $h\in K[t]$ monic of degree $5$, $h(0)\ne0$
\cite[Proposition 6.1, Theorem 7.6(2)]{GGV1}.
\end{enumerate}
Moreover $h$ has a single root: $h=(t-c)^5$ with $c\in K^\times$.
\end{hypothesis}

\begin{theorem}\label{main}
There is no pair $(P,Q)$ as in Standing data~\ref{data}.
\end{theorem}

\begin{remark}\label{roots}
A root of multiplicity $k$ of $h$ which satisfies inequality (5.9) of
\cite[Proposition 5.18]{GGV1}, that is $2k\ge 14/3$, generates the regular corner
$(2,0)+k(1/7,1)$ of a $(2,3)$-pair in $L^{(7)}$, and such a root exists
\cite[Propositions 5.16, 5.18]{GGV1}; so $k\ge3$. The last condition of the standing data
is the case $k=5$, with corner $(19/7,5)$; it is the only shape with these degrees in the
list of \cite[Section 6]{GGV4}. If $h$ has no root of multiplicity at least $4$, then $k=3$,
which is impossible by the arithmetic of Lemma~\ref{corner} below: the corner $(17/7,3)$
admits neither Case I nor Case II. The remaining case $h=(t-c)^4(t-c')$, with corner
$(18/7,4)$, is not excluded by that arithmetic alone; for it we rely on \cite{GGV4}.

The first arXiv version of \cite{GGHV3} (August 2017) listed the shape of the standing data
among those discarded, assuming that two expressions $I_M$ and $I_m$ for the intersection
number of a Jacobian pair, due to Y.~Xu, coincide. The published version \cite{GGHV3}
establishes the formula $I_M$ but only an inequality for $I_m$, and no longer contains that
list. To our knowledge the shape has not been excluded elsewhere.
\end{remark}

\section{The left side}
\begin{lemma}\label{left}
There is $g=g_2v^2+g_3v^3+g_4v^4\in K[v]$ such that
\[
\hat P(z,v):=P\bigl(zv^5+g(v),\,v^{-1}\bigr),\qquad \hat Q(z,v):=Q\bigl(zv^5+g(v),\,v^{-1}\bigr)
\]
are polynomials in $z,v$. Give $z$ the weight $2$ and $v$ the weight $1$. Then $\hat P$ has
weighted degree $28$ with top form $\lambda_P z^4(z-cv^2)^{10}$, $\hat Q$ has weighted degree
$42$ with top form $\lambda_Q z^6(z-cv^2)^{15}$, and
\[
\hat P_z\hat Q_v-\hat P_v\hat Q_z=-J\,v^3 .
\]
\end{lemma}
\begin{proof}
Apply the flip $\psi_1$ of \cite[Section 8]{GGV1}, so that the weight $(7,-1)$ becomes
$(\rho_0,\sigma_0)=(-1,7)$, with $\st_{\rho_0,\sigma_0}=(70,14)$ and $\en_{\rho_0,\sigma_0}=(0,4)$
for the flipped $P$, and $\frac1m\st=\frac1n\st=(35,7)$. Let $F$ be the element of
\cite[Theorem 2.6]{GGV1} for $(\rho_0,\sigma_0)$; then $v_{-1,7}(F)=6$. As in the proof of
\cite[Proposition 8.1]{GGV1}: if $\st(F)=(1,1)$ then $\en(F)\ne(1,1)$, since $F$ is not a
monomial \cite[Remark 2.5]{GGV1}, so $\en(F)\sim\en(P)\sim(0,1)$ and $\en(F)=(0,6/7)$,
which is impossible; hence $\st(F)\sim(35,7)$, so $\st(F)=(15,3)=\frac37(35,7)$ and $q=7$
in \cite[Corollary 7.4]{GGV1}. That corollary applies to the flipped pair and to every pair
obtained from it by a translation of the second variable by a Laurent monomial in the first
(the form $\ell_{\rho_0,\sigma_0}$, the degrees $v_{1,1}$, $v_{0,1}$ and $F$ are unchanged). It
yields: for every weight between $(1,-5)$ and $(\rho_0,\sigma_0)$ at which the pair has an
edge, the edge form of $P$ is a power $R^{14}$. In the original variables: for a weight
$(-s,1)$ with $s<5$ carrying an edge with end point $(14,70)$, the form is
$(xy^5-\gamma y^{5-s})^{14}$ up to a constant, so $s\in\mathbb Z$, and $s\ge2$ by the condition
on $\operatorname{Succ}_P(1,0)$. Here $(14,70)=\en_{7,-1}(P)$ is the starting point of the edge
at $\operatorname{Succ}_P(1,0)$, because $\deg P=84=v_{1,1}(14,70)$ (compare
\cite[Section 8]{GGV1}); and the statement applies at every stage of the process below, so
that no edge with a non-integer $s<5$ appears after a translation. The translation $x\mapsto x+\gamma y^{-s}$ removes this edge
and leaves the forms of smaller $s$ unchanged \cite[Proposition 3.9]{GGV1}. After at most
three such translations ($s=2,3,4$) no edge of weight $(-s,1)$, $s<5$, has end point
$(14,70)$. Since the weight $(-5,1)$ lies within a half-turn of $(7,-1)$, the point $(14,70)$
is then still leading for $(-5,1)$ \cite[Remark 2.10, Proposition 3.7]{GGV1}; hence every
monomial $x^iy^j$ of the translated $P$ satisfies $j\le 5i$, that is, $x^iy^j=z^iv^{5i-j}$ is
a monomial in $z=xy^5$, $v=y^{-1}$. The same holds for $Q$. For every weight $(-s,1)$ with
$s<5$ the values of $P$ and $Q$ are positive, since $(14,70)$ and $(21,105)$ remain in the
supports of the translated polynomials and $v_{-s,1}(14,70)=14(5-s)$,
$v_{-s,1}(21,105)=21(5-s)$. At a weight where $P$ has an edge, \cite[Proposition 7.3]{GGV1}
with $T_0=Q$ (its hypothesis on the brackets holds, because $[Q,P]$ is a constant) gives
$[\ell(Q),\ell(P)]=0$ and proportional values, so $\ell(Q)\sim R^{21}$ and the same translation
applies. At the remaining weights the leading forms commute by
\cite[Proposition 1.13]{GGV1}, so $\ell(Q)$ is proportional to a power of the monomial
$\ell(P)$ \cite[Proposition 2.1(2)]{GGV1}, that is, $\ell(Q)$ is the monomial at $(21,105)$.
Hence $j\le5i$ on the support of $Q$.

A translation $x\mapsto x+\gamma y^{-s}$ with $s<7$ replaces $x^iy^j$ by monomials
$x^{i-r}y^{j-sr}$ of $(7,-1)$-weight $7i-j-(7-s)r$, so (D1) holds for the translated pair
with the same leading forms. Since $x^iy^j=z^iv^{5i-j}$ has $7i-j=2i+(5i-j)$, the bound
$7i-j\le28$ is the weighted degree bound, and for $x=zv^5$, $y=v^{-1}$ one has
$x^4(xy^7-c)^{10}=z^4(z-cv^2)^{10}$, which gives the top form; likewise for $Q$.
The Jacobian follows from $dx\wedge dy=-v^3\,dz\wedge dv$.
\end{proof}

\section{The right side}
Write $X:=x^{1/7}$, so that $L^{(7)}=K[X^{\pm1},y]$.
\begin{lemma}\label{corner}
There are $\lambda\in K^\times$ with $\lambda^7=c$ and $\lambda_2,\lambda_3\in K$ such that,
with
\[
Y:=\eta+\lambda X^{-1}+\lambda_2X^{-2}+\lambda_3X^{-3},\qquad
P_1(X,\eta):=P\bigl(X^7,Y\bigr),\qquad Q_1(X,\eta):=Q\bigl(X^7,Y\bigr),
\]
and with the weight $W(X^i\eta^j):=3i-11j$, every monomial of $P_1$ has $W\le4$ and every
monomial of $Q_1$ has $W\le6$. The monomials of $P_1$ with $W=4$ lie between $X^5\eta$ and
$X^{38}\eta^{10}$, both with non-zero coefficient; those of $Q_1$ with $W=6$ lie between $X^2$
and $X^{57}\eta^{15}$, both with non-zero coefficient.
\end{lemma}
\begin{proof}
In $\tilde z:=x^{1/7}y$ one has $\ell_{7,-1}(P)=\lambda_Px^4(\tilde z^7-c)^{10}$, so every root $\lambda$
of $\tilde z^7=c$ has multiplicity $10\ge\frac{m}{l}\frac{a\rho+bl\sigma}{\rho+\sigma}=\frac{14}{3}$
(with $l=1$, $(a,b)=(7,35)$, $(\rho,\sigma)=(7,-1)$). By \cite[Proposition 5.18]{GGV1} the
automorphism $\varphi(y)=y+\lambda x^{-1/7}$ gives a $(2,3)$-pair $(\varphi P,\varphi Q)$ in
$L^{(7)}$ with a regular corner at $A_1:=(2,0)+5(1/7,1)=(19/7,5)$, of direction
$(\rho',\sigma')<(7,-1)$. We follow this corner as in the proof of
\cite[Proposition 5.19]{GGV1}. Case II is impossible, because
\cite[Proposition 5.14(4)]{GGV1} requires $\gcd(19,5)>1$. In Case III,
\cite[Proposition 5.17]{GGV1} gives $\rho'\mid7$, hence $\sigma'/\rho'=-j/7$ with
$2\le j\le6$, and the translation $y\mapsto y+\lambda'x^{-j/7}$ produces a $(2,3)$-pair in
$L^{(7)}$ with a regular corner at the same point $A_1$ and a smaller direction. After
finitely many steps Case I occurs, for a pair $(P_1,Q_1)$ and a direction $(\rho,\sigma)$.
There $[\ell(P_1),\ell(Q_1)]\ne0$, so
$v_{\rho,\sigma}(P_1)+v_{\rho,\sigma}(Q_1)=\rho+\sigma$ \cite[Proposition 1.13]{GGV1}, while
$\en(P_1)=2A_1=\frac23\en(Q_1)$ \cite[Corollary 5.7(2)]{GGV1}. Hence
$2(\tfrac{19}{7}\rho+5\sigma)=\tfrac25(\rho+\sigma)$, that is $(\rho,\sigma)=(21,-11)$,
$v(P_1)=4$, $v(Q_1)=6$. By \cite[Proposition 5.13]{GGV1} either
$\frac12\st(P_1)=(a'/7,0)$ with $a'\in\mathbb Z$, which would give $6a'=4$; or
$\{\st(P_1),\st(Q_1)\}=\{(k/7,0),(1-k/7,1)\}$ with $k\in\mathbb N$. If $\st(P_1)=(k/7,0)$
then $3k=4$; so $\st(Q_1)=(k/7,0)$ with $3k=6$, that is $\st(Q_1)=(2/7,0)$ and
$\st(P_1)=(5/7,1)$. The directions of the Case III steps lie strictly between $(21,-11)$
and $(7,-1)$, so $j\in\{2,3\}$, each at most once. Finally
$v_{21,-11}(x^{i/7}y^j)=3i-11j$, and $\en(Q_1)=(57/7,15)$.
\end{proof}

\section{Common coordinates}
Let $\mathcal A$ be the set of formal sums $\sum c_{ij}X^i\eta^j$ ($i\in\mathbb Z$,
$j\ge0$) such that, for every $r$, only finitely many terms have $W=3i-11j\ge r$. It is a
ring containing $K[X^{\pm1},\eta]$; for $f\ne0$ let $W(f)$ be the largest weight of its terms
and $\ell(f)$ the sum of the terms of that weight. Then $\ell(fg)=\ell(f)\ell(g)$ and
$W(fg)=W(f)+W(g)$, and $1+\varepsilon$ is invertible in $\mathcal A$ when $W(\varepsilon)<0$.
\begin{lemma}\label{coord}
Let $g$, $\lambda,\lambda_2,\lambda_3$ be as in Lemmas~\ref{left} and~\ref{corner}, and put
\[
\zeta:=z-c\,v^2-\kappa_1v-\kappa_2,\qquad \kappa_1:=7\lambda^5\lambda_2,\quad
\kappa_2:=7\lambda^3(\lambda\lambda_3+2\lambda_2^2).
\]
Write $\hat P=\sum p_{ab}\zeta^av^b$ and $\hat Q=\sum q_{ab}\zeta^av^b$ in $K[z,v]=K[\zeta,v]$.
Then $p_{ab}\ne0$ implies $3b-2a\le4$, and $q_{ab}\ne0$ implies $3b-2a\le6$. Moreover
$p_{1,2}\ne0$ and $q_{0,2}\ne0$.
\end{lemma}
\begin{proof}
In $\mathcal A$ the element $Y$ of Lemma~\ref{corner} is $\lambda X^{-1}(1+\varepsilon)$
with $W(\varepsilon)<0$; it is invertible. The assignment
$v\mapsto Y^{-1}$, $z\mapsto X^7Y^5-g_2Y^3-g_3Y^2-g_4Y$ defines a ring morphism
$K[z,v]\to\mathcal A$ which sends $\hat P$ to $P_1$ and $\hat Q$ to $Q_1$, because
$P(x,y)=\hat P\bigl((x-g(y^{-1}))y^5,y^{-1}\bigr)$ in $K[x,y^{\pm1}]$. Expanding, the image
of $v$ has $W=3$ and leading term $X/\lambda$, and the image of $\zeta$ has $W=-2$ and
leading term $7\lambda^4\eta X^3$: the terms of weights $6$, $3$, $0$ cancel by the choice
of $c=\lambda^7$, $\kappa_1$, $\kappa_2$, and no monomial has weight $-1$. Hence the image of
$\zeta^av^b$ has leading term a non-zero multiple of $\eta^aX^{3a+b}$, of weight $3b-2a$,
and these monomials are distinct for distinct $(a,b)$. Therefore, for a non-zero polynomial,
$W\bigl(\sum c_{ab}\zeta^av^b\bigr)=\max\{3b-2a:c_{ab}\ne0\}$, and its leading part is the
image of the corresponding terms. Lemma~\ref{corner} gives $W(\hat P)=4$, $W(\hat Q)=6$; the
monomials $X^5\eta$ and $X^2$ correspond to $\zeta v^2$ and $v^2$.
\end{proof}

\section{The finite system}
By Lemmas~\ref{left} and~\ref{coord}, and since the substitution
$z=\zeta+cv^2+\kappa_1v+\kappa_2$ preserves the weighted degree ($\zeta$ of weight $2$) and
turns the top form of $\hat P$ into $\lambda_P\zeta^{10}(\zeta+cv^2)^4$, a pair as in the
standing data yields a solution of the following system.
\begin{enumerate}[label=(S\arabic*),leftmargin=3em]
\item $\hat P=\sum p_{ab}\zeta^av^b$ with $a,b\ge0$, $2a+b\le28$, $3b-2a\le4$;
$\hat Q=\sum q_{ab}\zeta^av^b$ with $a,b\ge0$, $2a+b\le42$, $3b-2a\le6$; and $p_{1,2}\,q_{0,2}\ne0$.
\item $\hat P_\zeta\hat Q_v-\hat P_v\hat Q_\zeta=-J\,v^3$ with $J\in K^\times$.
\item The part of $\hat P$ on the line $2a+b=28$ is $\lambda_P\,\zeta^{10}(\zeta+c\,v^2)^4$,
with $\lambda_P,c\in K^\times$.
\end{enumerate}
Call the terms with $3b-2a=4-k$ the \emph{layer $k$} of $\hat P$ and those with $3b-2a=6-k$
the layer $k$ of $\hat Q$, and write $\hat P=\sum_{k\ge0}P_k$, $\hat Q=\sum_{k\ge0}Q_k$. The
bracket of a term of layer $i$ of $\hat P$ with a term of layer $j$ of $\hat Q$ is a
monomial $\zeta^av^b$ with $3b-2a=9-(i+j)$, and $v^3$ has $3b-2a=9$. So (S2) is equivalent to
the \emph{equations of order $k$}:
\begin{equation}\label{order}
\sum_{i+j=k}\{P_i,Q_j\}=\begin{cases}-J\,v^3,&k=0,\\ 0,&k\ge1,\end{cases}
\qquad \{f,g\}:=f_\zeta g_v-f_vg_\zeta .
\end{equation}
\begin{lemma}\label{normal}
If \textup{(S1)--(S3)} has a solution, it has one with $c=1$, $\lambda_P=\frac1{12}$, $J=-2$,
\begin{align*}
P_0&=\zeta v^2\bigl(1+\tfrac54s+\tfrac12s^2+\tfrac1{12}s^3\bigr),\qquad s:=\zeta^3v^2,\\
Q_0&=v^2\bigl(1+5s+\tfrac{16}{3}s^2+\tfrac83s^3+\tfrac23s^4+\tfrac2{27}s^5\bigr),
\end{align*}
and $p_{0,0}=q_{0,0}=q_{10,8}=0$.
\end{lemma}
\begin{proof}
The system is preserved by $(\hat P,\hat Q)\mapsto(\gamma\hat P(\alpha\zeta,\beta v),
\delta\hat Q(\alpha\zeta,\beta v))$, which multiplies $p_{1,2}$ by $\gamma\alpha\beta^2$,
$q_{0,2}$ by $\delta\beta^2$, $c$ by $\beta^2/\alpha$ and $\lambda_P$ by $\gamma\alpha^{14}$.
So we may assume $p_{1,2}=q_{0,2}=c=1$ and $\lambda_P=\frac1{12}$; the remaining freedom is
$\alpha^{12}=1$, $\beta^2=\alpha$, $\gamma=\alpha^{-2}$, which multiplies $s$ by $\alpha^4$, a
cube root of unity. By (S1) the layers of order $0$ are
$P_0=\zeta v^2(1+a_4s+a_7s^2+a_{10}s^3)$ and $Q_0=v^2(1+h_1s+\dots+h_5s^5)$, and
$a_{10}=\lambda_Pc^4=\frac1{12}$ by (S3). The equation of order $0$ then has exactly three
solutions, with $J=-2$, permuted by $s\mapsto\omega s$, $\omega^3=1$; one of them is the
pair displayed (ancillary script). Finally replace $\hat Q$ by
$\hat Q-12q_{10,8}\hat P-\mathrm{const}$ and $\hat P$ by $\hat P-\mathrm{const}$: this
preserves (S1)--(S3) and the layers of order $0$, since $\hat P$ has no term in layers $0$
and $1$ of $\hat Q$, and $p_{10,8}=\frac1{12}$.
\end{proof}
\begin{proposition}\label{nosol}
The system \textup{(S1)--(S3)}, normalised as in Lemma~\ref{normal}, has no solution.
\end{proposition}
\begin{proof}[Proof (exact computation)]
For $k\ge1$ the equation of order $k$ in \eqref{order} is
$\{P_k,Q_0\}+\{P_0,Q_k\}=-\sum_{0<i<k}\{P_i,Q_{k-i}\}$: a linear system
$A_kx_k=b_k$ in the vector $x_k$ of the coefficients of layer $k$ not fixed by (S3) or by
the normalisation, with a matrix $A_k$ of rational numbers and a right-hand side depending
on the earlier layers. Every solution satisfies $A_k^{\mathsf T}A_kx_k=A_k^{\mathsf T}b_k$,
whose general solution expresses $x_k$ through $b_k$ and those coordinates of $x_k$ which
remain free; substituting it, the entries of $A_kx_k-b_k$ are \emph{conditions}: polynomials
with rational coefficients in the free coordinates of the layers $\le k$, which vanish on
every solution. Carrying this out for $k=1,2,\dots$ (ancillary script):
\begin{enumerate}[label=(\Alph*),leftmargin=2.5em]
\item For $k\le23$ exactly five coordinates remain free, namely $q_{14,11}$, $q_{15,11}$,
$q_{14,10}$, $q_{15,10}$, $q_{13,8}$, and the script records $28$ distinct conditions. The ideal they
generate in the polynomial ring over $\mathbb Q$ in these five variables contains
$q_{14,11}$, $q_{15,11}$ and $q_{15,10}$ (Gr\"obner basis, Singular \cite{Singular}).
\item With $q_{14,11}=q_{15,11}=q_{15,10}=0$, for $k\le36$ the free coordinates are
$q_{14,10}$, $q_{13,8}$ and the script records $26$ distinct conditions; they generate the unit ideal
of $\mathbb Q[q_{14,10},q_{13,8}]$ (Gr\"obner basis, SymPy).
\end{enumerate}
By (A) the three coordinates vanish on every solution, and by (B) there is none.
Independently of this two-step argument, the $73$ distinct recorded conditions of orders $k\le30$ in
the five free coordinates generate the unit ideal (Gr\"obner basis, Singular; optional step
of the script).
\end{proof}
As a check of the procedure, the script repeats step (B) without condition (S3) (with the
same three coordinates equal to zero, orders $k\le36$): the conditions obtained all vanish
at the origin of the free coordinates.

\begin{proof}[Proof of Theorem~\ref{main}]
A pair as in the standing data gives a solution of (S1)--(S3), hence a normalised one by
Lemma~\ref{normal}, contradicting Proposition~\ref{nosol}.
\end{proof}

\section{Scope}
\begin{itemize}[leftmargin=2em]
\item \textbf{Proved here, relative to the cited results:} the reduction of
Theorem~\ref{main} to Proposition~\ref{nosol} (Lemmas~\ref{left}--\ref{normal}). The inputs
are (D1), which rests on \cite[Proposition 6.1, Theorem 7.6(2), Remark 3.1]{GGV1}, and
\cite[Theorem 2.6, Remarks 2.5, 2.10, 5.8, Corollaries 5.7, 7.4, Propositions 1.13, 2.1, 3.7,
3.9, 5.13, 5.14, 5.17, 5.18, 5.19, 7.3]{GGV1}, as indicated. The condition on
$\operatorname{Succ}_P(1,0)$ in the standing data is the one of
\cite[Corollary 5.21(4)]{GGV1}, which is established there for the standard pairs attached
to a minimal counterexample; the theorem is stated under this condition.
\item \textbf{Verified by exact computation:} Proposition~\ref{nosol}; the equation of
order $0$ in Lemma~\ref{normal}; the arithmetic of Lemma~\ref{corner} and
Remark~\ref{roots}; the leading terms in Lemma~\ref{coord} (ancillary file
\texttt{verify\_84\_126.py} in the folder \texttt{anc}; SymPy, and Singular for step (A),
for which the script also writes the input file). Step (A) was not obtained with SymPy
alone.
\item \textbf{Not claimed:} a statement on the plane Jacobian conjecture itself; on the
pairs with the same starting triple whose polynomial $h$ has more than one root (see
Remark~\ref{roots}). The other shape of maximal degree $126$ in \cite{GGV4}, with starting
corner $(12,30)$ and degrees $(126,84)$, is treated in the companion note \cite{N4}. The
same shape with $P$ and $Q$ exchanged is covered by exchanging them. No new bound on the
degree of a counterexample (see \cite{GGHV22} for the published one) is claimed here.
\item \cite[Proposition 7.3 and Corollary 7.4]{GGV1}, on which Lemma~\ref{left} rests, are
stated in \cite{GGV1} with the indication that their proofs mimic those of Proposition 7.1
and Corollary 7.2; they are applied here to Laurent translates, as in
\cite[Section 8]{GGV1} and in \cite{N1,N2}.
\item The argument has been checked only by the author with AI assistance (Claude,
Anthropic); it has not been validated by professionals.
\end{itemize}

\end{document}